\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[letterpaper,textwidth=6.28in,textheight=8.93in,top=1.04in,headheight=15pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{titlesec,fancyhdr}
\definecolor{ink}{HTML}{162F46}
\definecolor{teal}{HTML}{096961}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
 pdftitle={Uniform Bounds for Divisor Sums of Differences of Powers and Fixed-Support Integers},
 pdfauthor={Edgar Espinoza},pdfsubject={Number theory, reciprocal divisors and prime splitting}]{hyperref}
\pdftrailerid{}
\fancypagestyle{opening}{\fancyhead{}}

\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{teal}}{\thesubsection.}{.55em}{}
\titlespacing*{\section}{0pt}{14pt plus 2pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt}{4pt}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}\newcommand{\Z}{\mathbb Z}
\newcommand{\Zh}{\widehat{\mathbb Z}}
\newcommand{\Li}{\operatorname{Li}}\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ord}{\operatorname{ord}}\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\ph}{\varphi}
\newcommand{\vl}{\nu}\newcommand{\dd}{\,\mathrm d}
\newcommand{\Ip}{I_+}\newcommand{\Imi}{I_-}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\begin{document}
\thispagestyle{opening}
\noindent{\color{teal}\small\textsc{Number theory}\hfill 27 December 2026}
\par\vspace{9pt}\hrule height .5pt\vspace{14pt}
\noindent{\LARGE\bfseries\color{ink} Uniform Bounds for Divisor Sums of\\[4pt]
Differences of Powers and Fixed-Support Integers\par}
\vspace{10pt}
\noindent\href{https://orcid.org/0009-0003-9145-9019}{\large Edgar Espinoza}
\quad{\small Research direction and coordination \enspace$\cdot$\enspace ORCID 0009-0003-9145-9019}
\par\vspace{13pt}
\noindent\textbf{Abstract.}
Write \(I(N)=\sigma(N)/N\). For distinct coprime positive integers \(A,B\)
supported on a fixed finite set \(S\) of primes, let \(m\) be the greatest
common divisor of the absolute prime valuations of \(A/B\). We prove
\[
 \max\{I(|A-B|),I(A+B)\}\ll_S m/\ph(m).
\]
The order is sharp along a sequence. In particular, \(I(2^n-3)\) is bounded
for \(n\ge2\), strengthening the bound asked for by Erd\H{o}s. The proof
combines a uniform count of splitting primes with a sieve whose lower
cutoff varies with \(m/\ph(m)\). We use the zero-free theorem reported by
Cureton and Thorner and the effective Chebotarev theorem of Frei, Sofos
and Widmer. We also characterize bounded fixed shifts, determine the
joint order of the two signs under independent bounds on prime support
and content, and give an odd progression on which \(I(2^n-3)>1.620468979990899425\).

\medskip\noindent{\small\textbf{2020 Mathematics Subject Classification.}
Primary 11N56. Secondary 11A25, 11N36, 11R45, 11T06.}
\par\medskip
\noindent{\small\color{ink}\textbf{Verification.} Primarily AI-generated research and text.
The proofs underwent adversarial AI review and mathematical adjudication.
There has been no independent human mathematical verification. See
Section~\ref{sec:credit} for the contribution record and external inputs.}

\section{Introduction}
In the last paragraph of p.~47 of his 1971 paper \cite{Erdos},
Erd\H{o}s asks whether the sum of reciprocal divisors of \(2^n-3\) is
eventually bounded by a constant times \(\log\log n\). He had obtained
this order for \(a^n-1\) with fixed integer \(a>1\). The translation
changes a useful local condition. A prime \(q\mid 2^n-1\) has
\(\ord_q(2)\mid n\), whereas \(5\mid 2^3-3\) and \(4\nmid3\).
The shifted congruence can instead be tested using the prime factors of
\(q-1\). A single exponent fixes the residues for all these tests.

The distinction can already be seen in \(2^a-3^b\). With \((a,b)=1\)
the reciprocal divisor sum stays bounded, uniformly even as both
exponents vary. Allowing a large common exponent gives room for a
different phenomenon. Many primes can occur together because a single
multiple of their orders can be chosen. Our parameter measures precisely
the common powers visible in the rational quotient of the two inputs.

\subsection{Comparison with interval estimates}
Everest and Shparlinski \cite[Theorem 1, (1.11)]{ES} give a relevant
earlier statement on generalised exponential polynomials. Over \(\Q\)
the sequence \(E(h)=2^h-3\cdot1^h\) has coprime coefficients, distinct
bases with non-torsion quotient, minimal order two and no zero. Their
ideal norm becomes the positive integer modulus. With \(F(h)=I(2^h-3)\)
for \(h\ge2\), the printed all-divisor estimate specializes, on intervals
away from the first term, to
\[
 \sum_{N<h\le N+H}F(h)=c_EH+
 O_E\left(\log\log N+H\frac{\log\log H}{\log H}\right).
\]
Taken uniformly as printed, it implies the bound asked for by Erd\H{o}s.
Take \(H=\lceil\log\log n\rceil\), \(N=n-H\), and retain the last
positive term. Even if one takes the range \(H/\log\log N\to\infty\)
alone, a contrary subsequence with \(F(n)/\log\log n\to\infty\)
would permit \(H=\lceil\sqrt{F(n)\log\log n}\rceil=o(F(n))\).
Here \(F(n)=O(n)\) follows from the harmonic sum. This also contradicts
the estimate.

There is a specific difficulty in reconstructing the argument on
p.~42. For the product of the \(H\) terms, its logarithmic size
\(O(H(N+H))\) in (1.6) gives an allowance
\(O(\log(H(N+H)))\). This step alone does not recover the displayed
\(\log\log N\) dependence. We leave that inference open and make no
claim that the printed theorem is false. Our proof is independent of
that interval estimate. No global priority claim is intended.

\section{Main theorems}
All logarithms are natural. For \(N\ge1\) set
\(I(N)=\sum_{d\mid N}d^{-1}\), with positive divisors, so \(I(1)=1\).
Let \(S\ne\varnothing\) be a finite set of rational primes. A positive
integer supported on \(S\) may equal \(1\). For distinct coprime
positive inputs supported on \(S\) define
\begin{equation}\label{eq:m}
 v_p=\vl_p(A)-\vl_p(B),\qquad
 m=\gcd_{p\in S}|v_p|,\qquad M=m/\ph(m).
\end{equation}
Zero entries do not affect this gcd. At least one entry is nonzero,
and \(\ph(1)=1\). Write \(A=a^m,B=b^m,g=a/b\). Then \(g\) is
primitive, meaning that its valuation vector has gcd one.
Unique factorisation shows that \(m\) is the largest integer \(j\)
for which \(A/B\) is a rational \(j\)-th power. Put
\(\Imi=I(|A-B|)\) and \(\Ip=I(A+B)\).
The excluded coprime equality \(A=B=1\) gives a zero difference and
undefined content, although \(I(2)=3/2\).

\begin{thm}[Fixed support]\label{th:main}
Uniformly in these inputs,
\(\max(\Imi,\Ip)\ll_S M\).
The order cannot be replaced by \(o(M)\) in general.
The upper bound holds with constant depending on \(S,\delta\) if
one assumes only the prime-level zero-free regions in
Section~\ref{sec:external}.
\end{thm}

\begin{thm}[Fixed shifts]\label{th:dich}
Fix integers \(\beta\ge2\), \(c\ne0\). Then
\[
 \sup_{\substack{n\ge1\\\beta^n\ne c}}I(|\beta^n-c|)<\infty
 \quad\Longleftrightarrow\quad
 \beta,\ |c|\ \text{are multiplicatively independent}.
\]
In the independent case the reciprocal sum of prime divisors exceeding
\(y\ge2\) is \(O_{\beta,c}(1/\log y)\), uniformly in \(n\).
\end{thm}

The uniformity in the first theorem concerns a fixed set of primes.
A more precise form allows the primes themselves to vary. Define
\[
 H=\log\rad(AB),\qquad L=\log(e+R),\qquad Q=\max(1,U/L),
\]
where \(\rad\) denotes the product of distinct prime factors.
For \(R\ge\log3\), \(U\ge1\), let \(\mathcal B_{u,v}(R,U)\) be the
supremum of \(\Ip^u\Imi^v\) over a \emph{single} distinct coprime
positive pair subject to \(H\le R,M\le U\), with no height restriction.

\begin{thm}[Joint order]\label{th:joint}
For fixed real \(u,v\ge0\) one has
\[
 \mathcal B_{u,v}(R,U)\asymp_{u,v}
 \begin{cases}
 (LQ)^v,&u\le v,\\
 \max\{L^uQ^{(u+v)/3},\
 L^{(u+v)/2}Q^{u/3+7v/12},\
 (LQ)^v\},&u>v .
 \end{cases}
\]
In particular the largest sum index has order
\(L^{2/3}\max(L,U)^{1/3}\).
\end{thm}

The middle term reflects the square class of \(2\). At \(u=11/10\),
\(v=1\), \(Q=L^{1/2}\) the three powers of \(L\) are \(1.45,1.525,1.5\),
respectively. In particular an estimate obtained by maximizing the two
signs separately would miss a genuine constraint.

\section{Preliminaries}
For any selection of prime divisors of \(N\),
\begin{equation}\label{eq:euler}
 \prod_{q\ \mathrm{selected}}(1+1/q)\le I(N)
 \le\prod_{q\mid N}(1-1/q)^{-1},\qquad
 \log I(N)=\sum_{q\mid N}1/q+O(1).
\end{equation}
Indeed the local factor at \(q^j\) is
\(1+q^{-1}+\cdots+q^{-j}\), with logarithm \(1/q+O(q^{-2})\)
for \(j\ge1\). We also have \(I(cd)\le I(c)I(d)\), by multiplying
the two local geometric sums, with equality for coprime factors.

For \(q\nmid 2AB\), let \(o_q=\ord_q(g)\) and \(t=\vl_2(m)\).
The odd part of \(o_q\) must divide \(m\) for either sign.
Subject to that condition the exact criteria are
\begin{equation}\label{eq:order}
 q\mid A-B\ \Longleftrightarrow\ \vl_2(o_q)\le t,\qquad
 q\mid A+B\ \Longleftrightarrow\ \vl_2(o_q)=t+1.
\end{equation}
They follow from the order of \(g^m\) and the uniqueness of the element
of order two. No odd prime divides both values. Primes of \(AB\)
divide neither. The single prime 2 costs \(O(1)\) in each logarithm.

A necessary test may be far from sufficient. For instance, for
\(q=13,n=10\), \(3\cdot2^{-n}\equiv-1\pmod q\) is both a square
and a cube, yet \(q\nmid 2^n-3\). An additional restriction comes
from simultaneous parity. For \(q\mid 2^a-3^b,\ q>3\) one has
\(\leg2q^a=\leg3q^b\). At 5 both symbols are negative, and at 7
only the second is negative. Both primes dividing the difference
would force \(a,b\) even.

\section{External analytic inputs}\label{sec:external}
Write \(Z_\delta(K)\) for nonvanishing of the Dedekind zeta function
of \(K\) on \(\Re s>1-\delta,\ s\ne1\), at all heights, where
\(0<\delta\le1/2\). We use the following two separate results.

\begin{itemize}
\item Cureton and Thorner \cite[v2, Theorem 1.1]{CT} report
\(Z_{1/32}(K)\) for every number field \(K\). The boundary is open.
Their report credits AxiomProver with the proofs and Lean formalisation
\cite{Axiom}. We import the stated theorem as an external result.
\item For a finite Galois extension \(K/\Q\), degree \(D\),
absolute discriminant \(\Delta_K\), and conjugacy-stable set
\(C\subseteq G=\Gal(K/\Q)\), the count of unramified primes \(q\le x\)
with Frobenius in \(C\), under \(Z_\delta(K)\), satisfies
\begin{equation}\label{eq:fsw}
 \left|\pi_C(x)-\frac{|C|}{D}\Li(x)\right|
 \ll \frac{|C|}{D}x^{1-\delta}
 \left(\delta^{-1}\log\Delta_K+D\log x\right),\quad x>2 .
\end{equation}
This is Frei, Sofos and Widmer \cite[v2, Theorem 1.1]{FSW}, summed
over disjoint classes. The implied constant is absolute and effective.
The density factor multiplies the entire error. We use their theorem
with the width from \cite{CT} directly.
\end{itemize}

Thus the unqualified results below are deductions from stated external
theorems. The argument uses no critical-line theorem. If the first
input is withheld, each use of \eqref{eq:fsw} requires its stated
zero-free hypothesis. For Theorem~\ref{th:main} alone it suffices to
have \(Z_\delta\) with a common \(\delta\) for
\begin{equation}\label{eq:prime}
 K_{\ell,w}=\Q\left(\zeta_\ell,
 \left(\prod_{p\in S}p^{w_p}\right)^{1/\ell}\right),\quad
 \ell\notin S\cup\{2\}\ \text{prime},\quad
 0\le w_p<\ell,\quad w\ne0 .
\end{equation}
Here \(\zeta_j\) denotes a primitive \(j\)-th root of unity.
We never infer a zero-free region for composite levels from
\eqref{eq:prime}. The other analytic estimates we use are the prime
number theorem, Mertens' estimates \cite{MV} and the Brun--Titchmarsh
inequality \cite{BT} in the form
\(\pi(x;d,a)\le2x/(\ph(d)\log(x/d))\) for \(x>d\), \((a,d)=1\).

\section{Uniform counts for prime divisors}\label{sec:count}
\subsection{Degrees, ramification and the power test}
For primitive \(g>0\) as above and \(d\mid D'\), set
\(K=\Q(\zeta_{D'},g^{1/d})\), using the positive real root \(z\).
Its relative degree over the cyclotomic field is \(d\), except that it
is \(d/2\) when \(d\) is even and \(\sqrt g\) belongs to that field.
Indeed the relative group acts through translations
\(z\mapsto\zeta_d^i z\). Its size is the least positive \(j\) with
\(z^j\) in the base field. Such a real element generates a Galois
subfield over \(\Q\), since the cyclotomic group is abelian. All
conjugates are real roots of \(X^d-g^j\), hence its square is rational.
Primitivity gives \(d\mid2j\), proving the assertion. By the quadratic
conductor criterion \cite{Wash}, membership of \(\sqrt g\) is equivalent
to divisibility of \(D'\) by the absolute fundamental discriminant of its
quadratic field.

Only primes dividing \(AB D'\) can ramify, by the polynomial
discriminants away from these primes. For a Galois number field of
degree \(D\), Serre's bound \cite[Proposition 6]{Serre} gives
\begin{equation}\label{eq:disc}
 \frac{\log\Delta_K}{D}\le
 (1-D^{-1})\sum_{p\ {\rm ramified}}\log p+\log D
 \le H+3\log D'.
\end{equation}
The last inequality is for the fields just constructed and uses
\(D\le (D')^2\). In particular the exponents of \(a,b\) have disappeared.
At a prime \(q\nmid AB D'\), splitting completely requires and suffices
that \(q\equiv1\bmod D'\) and \(g\) be a \(d\)-th power modulo \(q\).
Indeed the conjugate roots are then all present and distinct after
reduction.

\subsection{An upper sieve}
We give the weights explicitly to keep track of uniformity in the
set of prime levels. Take a finite family of bad conditions indexed by
primes. Suppose the number satisfying all conditions over \(p\mid d\)
is \(X_0 f(d)+r_d\) for squarefree products of these primes, where
\(f\) is multiplicative and \(0<f(p)<1\). Include \(d=1\). Set
\[
 h(p)=\frac{f(p)}{1-f(p)},\quad
 G(D_0)=\sum_{d\le D_0}^{*} h(d),
\]
where the star here and below restricts to these squarefree products
and \(h\) is multiplicative. The number avoiding all the conditions is at most
\begin{equation}\label{eq:sieve}
 X_0/G(D_0)+\sum_{r,s\le D_0}^{*}|r_{[r,s]}|,
\end{equation}
where \([r,s]\) is the least common multiple. To see this, put
\(y_d=\mu(d)h(d)/G(D_0)\) for \(d\le D_0\) and zero otherwise,
where \(\mu\) is the M\"obius function. Define
\(f(r)\lambda_r=\sum_{r\mid d}^{*}\mu(d/r)y_d\).
Then \(\lambda_1=1\) and \(|\lambda_r|\le1\). In fact the numerator
of \(G(D_0)|\lambda_r|\) is
\[
 \prod_{p\mid r}(1+h(p))\sum_{\substack{b\le D_0/r\\(b,r)=1}}^*h(b)
 \le G(D_0)
\]
by adjoining all divisors of \(r\). For each object square the sum of
\(\lambda_r\) over the products of its bad primes. This majorizes the
avoidance indicator. Inversion gives \(\sum_{d\mid r}^{*}f(r)\lambda_r=y_d\)
where the summation variable is \(r\). Expanding
\(1/f((r,s))=\sum_{d\mid(r,s)}1/h(d)\) yields main coefficient
\(\sum_d^*y_d^2/h(d)=1/G(D_0)\), as asserted.

\begin{lem}\label{le:avoid}
For any subset \(\mathcal P\) of the primes in \([5,x^{1/4}]\), the number
of primes \(q\in(x,2x]\) with \(q\not\equiv1\bmod p\) for all
\(p\in\mathcal P\) is
\[
 \ll\frac{x}{\log x}\prod_{p\in\mathcal P}
 \left(1-\frac1{p-1}\right)
\]
with an absolute constant, for \(x\ge 3\).
\end{lem}
\begin{proof}
Sift integers on this interval through \(z_0=x^{1/100}\), excluding
zero at every prime and also one at the selected primes. With
\(\rho(p)=1+\ind_{p\in\mathcal P}\), CRT gives \(f(p)=\rho(p)/p\)
and error \(O(\rho(d))\) with \(\rho\) extended multiplicatively.
Take \(D_0=x^{1/8}\). Each lcm has at most \(3^{\omega(d)}\)
representations, where \(\omega\) counts distinct prime factors.
The total error is \(O(D_0^2(1+\log D_0^2)^5)\) by the sixfold
divisor function, summing five of its variables harmonically.

Normalizing the full product \(\prod(1+h(p))\) makes the summands
probabilities of products of independently selected primes with
inclusion probability \(f(p)\). The expected logarithm is at most
\(2\log z_0+O(1)\) by Mertens. Markov's inequality retains a fixed
positive fraction up to \(D_0\). The inverse product equals the Mertens
product times the additional factors displayed in the lemma, up to
\(z_0\). Restoring selected primes up to \(x^{1/4}\) costs a bounded
factor by Mertens. Even the smallest resulting main bound has order at
least \(x/\log^2x\), absorbing the error for large \(x\).
\end{proof}

\subsection{A count for the union of the two signs}
Let \(H_{A,B}(x)\) count distinct primes in \((x,2x]\) dividing
\((A-B)(A+B)\). We first use the full strip theorem, which yields
a strong estimate even for moving supports.

\begin{prop}\label{pr:union}
If \(x\ge(e+H)^{2048}\), then with an absolute implied constant
\[
 H_{A,B}(x)\ll M x/\log^2x+x^{1-1/64}.
\]
Consequently the reciprocal sum for the union above
\(\exp(2048(M+\log(e+H)))\) is \(O(1)\).
\end{prop}
\begin{proof}
Take \(D_0=x^{1/640}\). Among primes \(q\in(x,2x]\) excluding those
of \(2AB\), introduce one bad condition for each odd prime
\(\ell\le D_0,\ \ell\nmid m\). It is that \(q\equiv1\bmod\ell\)
and \(g\) is not an \(\ell\)-th power modulo \(q\).
Neither sign can meet this condition by \eqref{eq:order}.
For a squarefree product \(d\le D_0^2\) the intersection indicator equals
\[
 \sum_{j\mid d}\mu(j)
 \ind_{\{q\ \mathrm{splits\ completely\ in}\ \Q(\zeta_d,g^{1/j})\}} .
\]
Indeed for \(d\mid q-1\) the simultaneous power tests for the primes
of \(j\) are equivalent to the \(j\)-th power test. The degree is
\(j\ph(d)\), hence the density is
\(\sum_{j\mid d}\mu(j)/(j\ph(d))=1/d\).
By \eqref{eq:fsw} and \eqref{eq:disc} the remainder is
\(O(2^{\omega(d)}x^{1-1/32}(H+\log x))\), including deletion of
\(O(1+H)\) primes. The total in \eqref{eq:sieve} is
\(O(D_0^4x^{1-1/32}(H+\log x))=O(x^{1-1/64})\).

For \(P=2m\), grouping by radical gives
\[
 G(D_0)=\sum_{d\le D_0}^{*}\frac1{\ph(d)}
 \ge \sum_{\substack{j\le D_0\\(j,P)=1}}\frac1j
 \ge\frac{\ph(P)}P\sum_{j\le D_0}\frac1j
 \ge\frac{\log D_0}{2M}.
\]
The first inequality sums all powers of each prime in the radical.
For the second, separate the \(P\)-supported part of each integer and
extend that part to infinity. Applying the sieve with
\(X_0=\Li(2x)-\Li(x)\) proves the count. Divide by \(x\) and sum over
successive doubled intervals. The resulting tail above \(Y\ge(e+H)^{2048}\)
is \(O(M/\log Y+Y^{-1/64})\).
\end{proof}

\section{Proof of the fixed-support estimate}\label{sec:mainproof}
Proposition~\ref{pr:union} and Mertens already give the result with the
all-field input. We prove the more economical implication in
Theorem~\ref{th:main}. Put \(T=\log x\ge\max(T_0,M)\), with \(T_0\)
large enough in terms of \(S,\delta\). Use the levels
\[
 z=\max(5,T/M)<\ell\le Z=x^{\delta/2},
 \qquad \ell\notin S,\quad \ell\nmid m .
\]
For \(q\notin S\) counted by \(H_{A,B}(x)\), if \(\ell\mid q-1\)
at a retained level, write \(A/B=g_w u^\ell\), with
\(w_p\equiv v_p\bmod\ell\) in \([0,\ell-1]\) and
\(g_w=\prod p^{w_p}\). This vector is nonzero. The rational \(u\) is
a \(q\)-unit and \(g_w\equiv(\pm u^{-1})^\ell\bmod q\) since \(\ell\)
is odd. Thus \(q\) splits completely in \eqref{eq:prime}. A nonzero
valuation modulo \(\ell\) supplies degree \(\ell\) over the cyclotomic
field, since its ramification index there is one. The full degree is
\(\ell(\ell-1)\) and the log root discriminant is
\(O_S(1+\log\ell)\) by \eqref{eq:disc}.

Only one vector is used per level for a given pair. Applying
\eqref{eq:fsw} with the identity class and summing costs
\[
 \ll_{S,\delta}\frac{x}{T}\sum_{j>z}\frac1{j(j-1)}
      +x^{1-\delta/2}T
 \ll_{S,\delta}\frac{xM}{T^2}.
\]
All remaining primes avoid \(1\) at every retained level, so
Lemma~\ref{le:avoid} applies. Mertens gives a factor
\(\ll\log z/\log Z\) before removing levels. Omitting prime divisors of
\(m\) costs \(O(M)\), since for odd \(p\)
\[
 \left(1-\frac1{p-1}\right)^{-1}\bigg/\frac{p}{p-1}
 =1+\frac1{p(p-2)} .
\]
Omissions in \(S\) cost \(O_S(1)\) as a factor. Consequently
\begin{equation}\label{eq:window}
 H_{A,B}(x)\ll_{S,\delta}\frac{xM}{T^2}
 \big(1+\log(T/M)\big).
\end{equation}
The right side divided by \(x\) has a decreasing majorant, up to the
constant, whose integral in \(T\) from \(M\) to infinity equals 2.
Its initial value is \(1/M\). Summing with mesh \(\log2\) bounds the
reciprocal mass above \(\exp(\max(T_0,M))\) independently of \(M\).
Below this threshold Mertens gives \(\log M+O_{S,\delta}(1)\).
Equation~\eqref{eq:euler} proves the upper bound. Choosing \(z\) of
order \(T\) independently of \(M\) would lose the cancellation of the
logarithm at the starting point.

\section{The shifted powers of two}
\begin{cor}\label{co:erdos}
For \(n\ge2\) let \(F(n)=I(2^n-3)\). Then
\(\sup_{n\ge2}F(n)<\infty\), so \(F(n)=o(\log\log n)\).
Both \(I(|2^a-3^b|)\) and \(I(2^a+3^b)\) are uniformly bounded for
all coprime positive exponents \(a,b\). The same holds for
\(I(2^a3^b\pm1)\) in this range.
\end{cor}
\begin{proof}
The three vectors are \((n,-1),(a,-b),(a,b)\) on \(S=\{2,3\}\).
Each has gcd one. The first row has \(2^2-3=1\). The little-oh assertion
follows since \(\log\log n\to\infty\).
\end{proof}

The earlier estimate for this problem was
\(F(n)\ll_\epsilon(\log\log n)^{e^{-\gamma}+\epsilon}\)
for every fixed \(\epsilon>0\) and all sufficiently large \(n\),
where \(\gamma\) is Euler's constant. Choosing
\(0<\epsilon<1-e^{-\gamma}\) already answers the 1971 question.
The bounded result removes all growth with \(n\). Appendix~\ref{ap:tests}
gives a deduction of the earlier order from prime tests, with a parity refinement,
and explains why testing only small prime levels loses information.

\section{Sharpness and the support restriction}\label{sec:sharp}
For \(k\ge2\) let \(m_k=\lcm(1,\dots,k)\). For
\(A=2^{m_k}\), \(B=1\), Fermat's theorem gives
\[
 I(A-1)\ge\prod_{\substack{3\le p\le k+1\\p\ {\rm prime}}}(1+1/p)
 \gg\log k\asymp m_k/\ph(m_k).
\]
Indeed \(p-1\mid m_k\) for these odd primes, and the prime support of
\(m_k\) is exactly the primes through \(k\). Mertens gives the comparisons
since \(\prod_p(1-p^{-2})>0\). The prime 2 cannot enter the lower product.
This proves the sharpness assertion in Theorem~\ref{th:main}.

Even \(m=1\) and support of cardinality one do not suffice if the
prime may vary. By Dirichlet's theorem choose a prime congruent to
\(1\) modulo the product of the primes through \(k\), and pair it
with \(1\). The same lower product diverges. More quantitatively,
for fixed \(\beta\ge2\) put \(P_k=\prod_{p\le k,\ p\nmid\beta}p\)
and \(c=\beta+P_k\). For \(k\) larger than every prime of \(\beta\),
\((\beta,c)=1\) and \(c>1\), guaranteeing independence.
Taking \(n\equiv1\bmod\ph(P_k)\) forces every prime of \(P_k\).
For \(k=\lfloor(\log X)/2\rfloor\) the prime number theorem gives \(c\le X\)
eventually. Hence
\[
 \sup_{\substack{0<|c|\le X\\\beta,|c|\ {\rm independent}}}
 \limsup_{n\to\infty} I(|\beta^n-c|)\gg_\beta\log\log X .
\]

\section{Proof of the fixed-shift dichotomy}
\subsection{Independent inputs}
Let \(b_p=\vl_p(\beta)\) and \(c_p=\vl_p(|c|)\). Independence gives
a nonzero minor \(\Delta=b_pc_r-b_rc_p\). Apart from an equality
of magnitudes, which independence excludes, the gcd of the coordinates
\(nb_p-c_p\) divides \(\Delta\). On cancelling
\(d=(\beta^n,|c|)\mid |c|\), these coordinates remain unchanged.
Theorem~\ref{th:main} and \(I(dN)\le I(d)I(N)\) give boundedness for
either sign of \(c\). Proposition~\ref{pr:union}, with fixed support
and bounded \(M\), gives a count \(O_{\beta,c}(x/\log^2 x)\)
for sufficiently large \(x\). The primes of \(d\) contribute only a
fixed finite set. Dyadic summation gives the asserted tail, enlarging
the constant for bounded \(y\).

\subsection{Dependent inputs}
Dependence of the two nonnegative integral valuation columns gives
\(\beta=\gamma_0^v,\ c=\varepsilon\gamma_0^u\), where
\(\gamma_0\ge2\) is an integer that is no proper power,
\(v\ge1,\ u\ge0,\ \varepsilon=\pm1\). Indeed divide the first
column by the gcd of its entries. Any rational multiple of this
primitive vector with integral coordinates has integral multiplier.
This covers \(|c|=1\). Set \(v'=v/2^{\vl_2(v)}\) and
\(h=\min(\vl_2(u),\vl_2(v))\), with \(\vl_2(0)=\infty\).
For odd primes \(p\nmid\gamma_0 v\) write \(o_p=\ord_p(\gamma_0)\).
Use the population
\[
 \mathcal P_+=\{p:(o_p,v)=1\}\quad(\varepsilon=1),\qquad
 \mathcal P_-=\{p:\vl_2(o_p)=h+1,\ (o_p,v')=1\}\quad(\varepsilon=-1).
\]

For \(j\ge1\) count primes \(p\le x,\ p\nmid\gamma_0\) with
\(j\mid o_p\) by \(N_j(x)\), extending the order notation to all
such primes. Write \(D(1)=1\), since \(N_1(x)=\pi(x)+O_{\gamma_0}(1)\).
For each fixed \(j>1\), Wiertelak \cite[Theorem 2, (3.6)]{Wi} gives
\[
 \frac{N_j(x)}{\pi(x)}=D(j)+O_{\gamma_0,j}\left(
 \frac{(\log\log x)^{\omega(j)+3}}{\log^2 x}\right),
\]
where \(\omega(j)\) counts distinct prime factors. His base is
\(\gamma_0\) and his size conditions hold eventually for our finite
list of moduli. Moree \cite[Theorem 1]{Mo} attributes to Wiertelak
an error \(O_{\gamma_0,j}(x(\log\log x)^{\omega(j)+1}/\log^3 x)\)
about \(D(j)\Li(x)\). Changing the normalization alone does not
give that saving. We use only the displayed estimate.

Removing primes dividing \(2v\) costs \(O_v(1)\) in each count.
Inclusion--exclusion gives the natural densities
\[
 \delta_+=\sum_{d\mid\rad v}\mu(d)D(d),\qquad
 \delta_-=\sum_{d\mid\rad v'}\mu(d)
 \big(D(2^{h+1}d)-D(2^{h+2}d)\big).
\]
Both are positive by \cite[Theorem 6]{PS} for the subgroup generated
by \(\gamma_0\) over \(\Q\). Prescribe order valuation zero at every
prime of \(v\) for the first population, and zero at its odd primes
together with \(h+1\) at 2 for the second. An empty prescription has
density one. Alternatively, for positivity, \cite[Main Theorem 1]{Per}
gives positive Dirichlet density since the powers are Zariski dense
in the torus. This agrees with the natural density just established.

In reciprocal partial summation the error contributes a bounded
endpoint term and, by \(\pi(x)\ll x/\log x\) and \(u=\log x\), at most
a constant times \(\int_2^\infty(\log u)^{\omega(j)+3}u^{-3}\dd u<\infty\)
on the tail. Mertens' estimate and \(\sum_p p^{-2}<\infty\) now give
\[
 \sum_{p\le K,\ p\in\mathcal P_\varepsilon}1/p
   =\delta_\varepsilon\log\log K+O_{\gamma_0,v}(1),\quad
 \prod_{p\le K,\ p\in\mathcal P_\varepsilon}(1+1/p)
   \asymp_{\gamma_0,v}(\log K)^{\delta_\varepsilon}.
\]

For the positive sign let \(D\) be the lcm of the selected orders
through \(K\), using 1 for an empty lcm. Require \(j\equiv0\bmod D\)
and \(j\equiv-u\bmod v\). The moduli are coprime. For the negative
sign take the lcm \(D\) of their odd parts and impose the same two
conditions and \(j\equiv2^h\bmod 2^{h+1}\). Here \((D,2v)=1\).
The last congruence agrees with \(-u\) modulo
\(2^{\min(\vl_2(v),h+1)}\), including when \(u=0\).
Each order is then \(2^{h+1}d\), \(d\mid D\), so \(j/(2^hd)\)
is odd. In both cases \(\gamma_0^j\equiv\varepsilon\bmod p\)
for every selected prime.

Take the least positive solution and \(n=(j+u)/v\). Then
\(0<j\le2^{h+1}vD\) and
\(D\mid\lcm(1,\ldots,\lfloor K\rfloor)\), so \(\log n=O_{\beta,c}(K)\).
Since \(|\beta^n-c|=\gamma_0^u|\gamma_0^j-\varepsilon|\), we obtain
\[
 I(|\beta^n-c|)\gg_{\beta,c}(\log\log n)^{\delta_\varepsilon}
 \quad\text{infinitely often}.
\]
The divergent lower products preclude finitely many indices. The
argument excludes a zero row automatically and uses no uniform strip.
This completes Theorem~\ref{th:dich}.

\section{Quantitative consequences for the shifted sequence}
\subsection{Maxima and recurrence}\label{sec:max}
Put \(M_*=\sup_{n\ge2} F(n)\), and write \(M_0,M_1\) for the even
and odd suprema. No ordinary exponent maximizes \(F\), even on a
fixed residue class of positive modulus \(D\). For \(n>2\) put
\(B=2^n-3>1\). For any positive multiple \(h\) of
\(\lcm(D,\ph(B^2))\) one has
\[
 2^{n+h}-3=B(1+cB),\qquad c\in\Z_{>0}.
\]
The factors are coprime and \(I(1+cB)>1\). For \(n=2\) any later
allowed exponent works. Thus each progression supremum is a limsup.

There is a continuous extension of \(\log F\) to the profinite
integers \(\Zh=\varprojlim_d\Z/d\Z\). For \(q>3\) prime set
\[
 b(q,j)=\log\frac{\sum_{a=0}^j q^{-a}}{\sum_{a=0}^{j-1}q^{-a}},
 \quad E(q,j)=\ord_{q^j}(2),\quad
 \mathcal L(z)=\sum_{q>3}\sum_{j\ge1}b(q,j)
 \ind_{\{2^z\equiv3\bmod q^j\}} .
\]
The event is read modulo \(E(q,j)\) and is empty or a single residue.
For ordinary \(n\ge2\) the series telescopes to \(\log F(n)\).
As \(0<b(q,j)\le q^{-j}\), higher powers converge uniformly.
For first powers any finite subsum on \(q>y\) is bounded by
\(O(1/\log y)\) on the dense ordinary exponents by Theorem~\ref{th:dich}.
It has the same bound everywhere by periodicity. This proves uniform
convergence. Compactness gives a maximum on every closed residue
class, equal to the ordinary supremum by density. Appendix~\ref{ap:law}
quantifies approximation in distribution with several affine arguments.

\subsection{A reproducible lower bound}\label{sec:num}
\begin{prop}\label{pr:floor}
There is an odd arithmetic progression on which every \(n\ge2\)
satisfies \(F(n)>1.620468979990899425\).
\end{prop}
\begin{proof}
We supply a finite integer certificate. The companion tables
\texttt{crt.tsv} and \texttt{powers.tsv} and the checks in
Appendix~\ref{ap:compute} give an odd class modulo \(B\) forcing
126,612 prime powers with distinct bases at most 50 million. Their
local factors have product \(>1.602017587267396\).
The support of \(B\) lies below 25 million. For even \(m=2,4,\dots,24\)
the class fixes \(n\bmod m\) to the respective residues
\[
 (s_m)=(1,3,1,3,7,7,13,3,13,7,19,19).
\]
In this construction only, \(m\) denotes a cofactor.

At each fresh prime \(p>25\cdot10^6\) consider a prime \(q=mp+1\)
for which
\begin{equation}\label{eq:digit}
 2^{s_mp}\equiv 3^p\pmod q .
\end{equation}
Because \(1<2^m<q\), the order of \(2^m\) is \(p\). Its powers
are exactly the \(p\)-th roots of unity. Equation~\eqref{eq:digit}
therefore allows one class of \((n-s_m)/m\bmod p\), equivalently
one fresh class of \(n\bmod p\), forcing \(q\mid 2^n-3\).
Keeping at most one choice per \(p\) preserves compatibility by CRT.
Each \(q\) exceeds the original bases, and its predecessor's largest
prime factor uniquely recovers \(p\).

In the first two rows below take the first passing cofactor in increasing
order. In the third take \(p=12k-1,\ m=2\), when \(q=24k-1\) is
prime. Both 2 and 3 are squares modulo this \(q\), so Euler's criterion
gives \eqref{eq:digit}. In the last row take \(p=6k+1,\ m=4\)
and check \eqref{eq:digit}. The last two sets are disjoint modulo 3.
The right column sums \(\lfloor10^a/(q+1)\rfloor\).
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Range of \(p/10^6\)&\(a\)&Selected primes&Integer sum\\
\midrule
\((25,400]\)&17&2,443,298&473,858,880,684,828\\
\((400,6400]\)&18&30,195,526&3,610,925,433,345,506\\
\((6400,1280000]\)&18&1,136,616,757&2,703,218,167,185,342\\
\((6400,25600]\)&18&21,819,464&399,041,858,075,851\\
\bottomrule
\end{tabular}
\end{center}
For \(E_{10}(x)=\sum_{j=0}^{10}x^j/j!\) use
\(\log(1+1/q)>1/(q+1)\) and \(e^x>E_{10}(x)\) for \(x>0\).
Multiplying the base floor by \(E_{10}\) of the first scaled sum
and rounding down to 18 places gives \(1.609626904348732946\).
Multiplying this floor by \(E_{10}(6713185458606699/10^{18})\)
from the other three rows and rounding down gives the stated bound.
The proof needs neither a numerical upper bound nor a hypothesis
on the supply of prime pairs.
\end{proof}

The separate numerical supplement records larger calculations with
different levels of reproducibility. Their reported upper ceilings and
additional progressions are outside the proof of Proposition~\ref{pr:floor}.

\section{Two signs with variable support}\label{sec:sign}
\subsection{The distribution of the two-part of the order}
Let \(f>1\) be the squarefree positive integer representing the square
class of \(g\). Ignore temporarily the odd-order condition in
\eqref{eq:order}. Write \(\mathcal D_\pm\) for the remaining conditions
at \(q\nmid 2AB\), and \(d_t^\pm\) for the entries of the following table.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Case&\(d_t^+\)&\(d_t^-\)\\
\midrule
\(f\ne2\)&\(2^{-t}/3\)&\(1-2^{1-t}/3\)\\
\(f=2,\ t=0\)&\(7/24\)&\(7/24\)\\
\(f=2,\ t=1\)&\(1/3\)&\(7/12\)\\
\(f=2,\ t\ge2\)&\(2^{-t-1}/3\)&\(1-2^{-t}/3\)\\
\bottomrule
\end{tabular}
\end{center}
\begin{lem}\label{le:sector}
Uniformly in primitive \(g,t\) and \(Y>X\ge(e+H)^{2048}\),
\[
 \sum_{X<q\le Y,\ q\in\mathcal D_\pm}1/q
 = d_t^\pm\log(\log Y/\log X)+O(1).
\]
\end{lem}
\begin{proof}
At scale \(x\) put \(\eta=1/640,\ K=\lfloor\eta\log x/\log2\rfloor+3\).
Use \(D'=2^{K+1},d=2^K\) in Section~\ref{sec:count}. A uniform
automorphism acts by a uniform unit \(c\bmod D'\) on roots of unity
and a translation \(i\bmod d\) on \(z\). When \(f\ne2\), the quadratic
conductor has an odd prime divisor and the translation is uniform.
When \(f=2\) its parity satisfies \((-1)^i=(2/c)\), the quadratic
character modulo 8, and it is uniform within this parity.
This follows by acting on \(z^{d/2}\) and using the degrees already proved.

For \(r=\vl_2(q-1)\le K\), the condition that \(g\) be a
\(2^j\)-th power for \(0\le j\le r\) is \(2^j\mid i\).
Indeed Frobenius fixes the relevant roots of unity and must fix a
radical. Thus \(\vl_2(o_q)=r-\min(r,\vl_2(i))\).
These are conjugacy-invariant tests. In the uniform cyclotomic model
\(r\) has probability \(2^{-r}\) for \(r\ge1\), until truncation.
In the unrestricted translation case the probability of order
valuation \(t+1\) given \(r>t\) is \(2^{t-r}\). Its weighted sum
is \(2^{-t}/3\). When \(f=2\), residues \(3,7,5\bmod8\) give
order valuations \(1,0,2\) respectively. For \(r\ge3\) the translation
is even. The probability of order valuation \(j\ge1\) becomes
\[
 \tfrac14\ind_{\{j=1,2\}}+\sum_{r\ge\max(3,j+1)}2^{j-2r}.
\]
These sums and \(d_t^-=1-\sum_{a\ge t}d_a^+\) give the table.

The omitted \(r>K\) have model mass at most \(2^{-K}\) and cost
\(O(x^{1-\eta}+1)\) by counting integers. By \eqref{eq:fsw} the
remaining count through \(x\) has error
\(O(x^{1-1/32+2\eta}(H+\log x))\), with a further \(O(1+H)\)
for excluded primes. Above the specified threshold the total error
is \(O(x^{1-\eta})\). Partial summation proves the lemma.
\end{proof}

\subsection{Upper bound in Theorem~\ref{th:joint}}
Split the reciprocal sums at \(X=(e+R)^{2048}\). Below \(X\) the total
mass is at most \(\log L+O(1)\). A sum prime other than 2 must be
\(1\bmod P,\ P=2^{t+1}\). Its population has reciprocal mass
at most \(2^{-t}\log L+O(1)\), uniformly in \(t\).
Indeed through \(2P\) the cost is \(O(1/P)\).
Partial summation of Brun--Titchmarsh up to \(e^P\) costs
\(O((1+\log P)/\ph(P))\). Beyond \(e^P\), \eqref{eq:fsw} in the
cyclotomic field for the identity class has integrable error
\(O(x^{1-1/32}\log(xP))\), giving the assertion also when \(X\le e^P\).

By Proposition~\ref{pr:union} the contribution beyond
\(\exp(2048(U+L))\) is bounded. From \(X\) to this point the length
on the \(\log\log\) scale is \(\log Q+O(1)\). Lemma~\ref{le:sector}
charges at most \((u d_t^++v d_t^-)\log Q+O_{u,v}(1)\).
For \(u\le v\) the union suffices throughout. Suppose \(u>v\), and
write \(a_0=\log L,\ b_0=\log Q\). The small prime charge is at most
\([v+(u-v)2^{-t}]a_0+O_{u,v}(1)\).
At \(t=0\) the generic pair dominates. At \(t=1\) the exceptional
pair dominates. For \(t\ge2\) the total up to bounded error is at most
\[
 [v+(u-v)z]a_0+[v+(u-2v)z/d]b_0,\quad
 z=2^{-t},\quad d=3\ \text{or}\ 6 .
\]
This affine function is bounded by its larger endpoint at \(0,1/2\).
At \(1/2\) the exceptional \(t=1\) coefficient of \(b_0\) exceeds
the two extrapolations by \((2u-v)/12\) and \((u-v)/4\), respectively.
At zero the charge is \(v(a_0+b_0)\). Exponentiating yields the
three claimed alternatives.

\subsection{Simultaneous lower bounds}
We first realize large small-prime products at \(m=1\). For large
\(R\), put \(y=c_0R\) with \(c_0>0\) a sufficiently small absolute
constant. Take \(g\) to be an odd positive integer congruent to
\(3\bmod9\) and to \(-1\) at all primes \(5\le q\le y\).
The least positive CRT representative has
\(\log g\le\log18+\sum_{5\le q\le y}\log q\le R\) by the prime
number theorem. Its valuation at 3 is one, so it is primitive with
\(f\ne2\). Pair \(g\) with 1. The sum index is \(\gg L\).
Replacing \(-1\) by \(1\) gives this lower bound for the difference.
This CRT choice avoids any need to bound the least prime in a progression.

When \(U\) exceeds a sufficiently large absolute multiple of \(L\),
let \(m_0\) be the odd part of the lcm through \(\lfloor e^{cU}\rfloor\).
By Mertens a small absolute \(c>0\) ensures \(m/\ph(m)\le U\)
for \(m=m_0\) or \(2m_0\). Every odd part of \(o_q\) through
\(e^{cU}\) divides \(m_0\). For the first term take the preceding
\(g\) with residues \(-1\) and use \(A=g^{m_0},B=1\).
The small primes persist, and Lemma~\ref{le:sector} on
\((X,e^{cU}]\) gives mass \(\frac13\log Q+O(1)\) to each sign.

For the middle term put \(m=2m_0,\ g=2b_0^2\) with \(b_0\) odd
(here \(b_0\) is an integer). At \(q\le y,\ q\equiv1\bmod4\),
choose \(g\bmod q\) of order four. This is a square at
\(q\equiv1\bmod8\) and a nonsquare at \(q\equiv5\bmod8\),
so its quotient by 2 is a square. At \(q\equiv3,7\bmod8\) choose
\(-1,1\) respectively, again twice a square. CRT gives \(b_0\) with
\(\log(2b_0)\le R\) on decreasing \(c_0\), whence \(H\le R\).
The valuation at 2 guarantees primitivity. The two signs now each get
half the small reciprocal mass up to \(O(1)\), by the prime number
theorem in the fixed classes modulo 4. The larger primes give the
pair \((1/3,7/12)\) in Lemma~\ref{le:sector}.

For bounded \(R\) take \(g=3,2\) in these constructions, absorbing
the bounded small factors. The full lcm through \(\lfloor e^{cU}\rfloor\)
with \(g=2\) gives difference index \(\gg U\) by Section~\ref{sec:sharp}.
Together with the small-prime difference construction this realizes
\((LQ)^v\) as a lower bound. When \(U\ll L\), \(Q\) is bounded
and the constructions at \(m=1\) suffice, using any admissible pair
if \(R\) too is bounded. This proves Theorem~\ref{th:joint}.

\subsection{Fixed support and prescribed contents}\label{sec:deficit}
For fixed \(S\), Lemma~\ref{le:sector} and the tail in
Proposition~\ref{pr:union} imply \(\Ip\ll_S M^{1/3}\). This is
sharp on every nonempty \(S\). Take \(g\) an odd prime of \(S\) and
\(m\) the odd part of the lcm through \(k\), or \(g=2\) and twice that
odd part when \(S=\{2\}\). Then \(M\asymp\log k\), and all odd
parts of orders through \(k\) divide \(m\). The table gives the lower bound.
The following finer criterion describes the loss for any prescribed \(m\).

\begin{prop}\label{pr:def}
For odd primes \(\ell\) put \(h_\ell=\ell^{1+\vl_\ell(m)}\),
\(H_0(x)=\sum_{h_\ell\le x}h_\ell^{-1}\), and
\[
 J=\int_1^M\min(1,H_0(e^u))\frac{\dd u}{u}.
\]
For the difference put \(P=1\), for the sum \(P=2^{t+1}\).
There exist positive constants \(c_S,C_S\) such that
\[
 c_SJ/P-C_S\le d_t^\pm\log M-\log I_\pm\le C_SJ/P+C_S .
\]
Thus \(I_\pm\asymp M^{d_t^\pm}\) along a family precisely when
\(J/P\) stays bounded there.
\end{prop}
The proof is in Appendix~\ref{ap:def}. For the difference the criterion
for order \(M\) itself is bounded \(J+2^{-t}\log M\), by the table.

\section{Limits and open questions}
The constants in a fixed-support inequality need not be uniform in
the support. If the two inputs share a factor supported on \(S\), one
may first cancel it without changing \eqref{eq:m}, at a cost at most
\(\prod_{p\in S}(1-1/p)^{-1}\) by \eqref{eq:euler}. There is no such
bound for an unrestricted common factor. The polynomial comparison
in Appendix~\ref{ap:ff} illustrates the effect of a common exponent
modulus in a different setting.

The exact values of \(M_0,M_1,M_*\) and the structure of the maximizing
profinite exponents remain open here. It would be useful to determine
optimal leading constants in Theorem~\ref{th:joint}, including the
transitions between its three terms. A further question is whether
one can obtain the fixed-support bound without using a fixed-width
zero-free theorem. The divergence in Appendix~\ref{ap:tests} gives a
specific obstruction to one truncation of the prime tests.

\section{AI methodology and verification}\label{sec:credit}
The project records credit Edgar Espinoza with selecting the questions,
directing the programme and coordinating decisions. AI systems
developed the mathematical arguments and generated most of the text.
Espinoza identifies the reported research tools as Anthropic's Claude
and Fable and OpenAI's Astra. OpenAI ChatGPT prepared this edition
and its corrections. Exact runtime identities remain unverified. The research process included
theorem extraction, adversarial AI review, dependency checks and
mathematical adjudication. The moving lower cutoff in
\eqref{eq:window} and the proof of the mixed-level calculation in
Appendix~\ref{ap:tests} arose during review. A first version of the
prime-level estimate lost a factor \(\log(2M)\).

No independent human mathematical verification or formal certification
of this paper has been obtained. The external formalisation reported
in \cite{CT,Axiom} concerns the analytic input. We have not replayed
its proof-assistant kernel or independently certified external work.
Computations supporting Proposition~\ref{pr:floor} have been repeated
for this edition. They certify finite inequalities, independently of the
asymptotic proofs.

\section*{Acknowledgments and attribution}
The question is due to Erd\H{o}s. The earlier interval result of
Everest and Shparlinski is material to the history of the question.
The analytic tools, classical order results and finite-field argument
are credited where used. The accompanying claim register records the
development of the results and the limits of the numerical evidence.
Corrections and independent checks are welcome.

\smallskip\noindent\textbf{Materials.}
The companion archive, version 1.0.0-rc.2, includes the
\href{../scripts/base.py}{certificate verifier},
\href{../results/extension.tsv}{first enumeration},
\href{../results/upper.tsv}{extended enumeration} and
\href{../results/pairs.tsv}{prime-pair totals}.
Links are relative to the manuscript in the release tree.
See the accompanying notices for manuscript and software terms.
Third-party material retains its own terms.

\begingroup
\small
\bibliographystyle{unsrt}
\bibliography{P37_PUBLICATION_REFERENCES_V2}

@article{Erdos,
  author={Erd{\H{o}}s, Paul}, title={On the sum {$\sum_{d\mid 2^n-1}d^{-1}$}},
  journal={Israel Journal of Mathematics}, volume={9}, year={1971}, pages={43--48},
  note={\href{https://www.renyi.hu/~p_erdos/1971-14.pdf}{Original scan}, especially p.~47}
}

@article{ES,
  author={Everest, Graham and Shparlinski, Igor},
  title={Divisor sums of generalised exponential polynomials},
  journal={Canadian Mathematical Bulletin}, volume={39}, number={1}, year={1996}, pages={35--46},
  note={\href{https://doi.org/10.4153/CMB-1996-005-5}{doi:10.4153/CMB-1996-005-5}}
}

@misc{CT,
  author={Cureton, Dean and Thorner, Jesse},
  title={A quasi-{R}iemann hypothesis for {D}edekind zeta functions},
  howpublished={\href{https://hexagonmath.org/2610.00200v2}{Hexagon 2610.00200v2}},
  year={2026}, note={\href{https://hexagonmath.org/pdf/2610.00200v2}{Report}, Theorem 1.1, p.~3. Proofs and {L}ean formalisation attributed to {AxiomProver}}
}

@misc{Axiom,
  author={{Axiom Math}}, title={{DedekindZetaZeroFree}},
  howpublished={\href{https://github.com/AxiomMath/DedekindZetaZeroFree/tree/09afbb4ce6570c1615d58509dc197fc9f0956b7d}{Formalisation repository, revision 09afbb4}},
  year={2026}
}

@misc{FSW,
  author={Frei, Christopher and Sofos, Efthymios and Widmer, Martin},
  title={Some applications of the quasi-{R}iemann hypothesis to class groups and small generators of number fields},
  howpublished={\href{https://arxiv.org/abs/2610.18491v2}{arXiv:2610.18491v2}}, year={2026},
  note={Theorem 1.1, p.~2}
}

@book{MV,
  author={Montgomery, Hugh L. and Vaughan, Robert C.},
  title={Multiplicative Number Theory {I}. Classical Theory},
  publisher={Cambridge University Press}, series={Cambridge Studies in Advanced Mathematics},
  volume={97},year={2007}
}

@article{BT,
  author={Montgomery, Hugh L. and Vaughan, Robert C.},
  title={The large sieve},journal={Mathematika},volume={20},year={1973},pages={119--134},
  note={\href{https://doi.org/10.1112/S0025579300004708}{doi:10.1112/S0025579300004708}}
}

@book{Wash,
  author={Washington, Lawrence C.},title={Introduction to Cyclotomic Fields},
  edition={Second},publisher={Springer},year={1997},series={Graduate Texts in Mathematics},volume={83}
}

@article{Serre,
  author={Serre, Jean-Pierre},title={Quelques applications du th{\'e}or{\`e}me de densit{\'e} de {C}hebotarev},
  journal={Publications Math{\'e}matiques de l'IH{\'E}S},volume={54},year={1981},pages={123--201},
  note={\href{https://www.numdam.org/article/PMIHES_1981__54__123_0.pdf}{Proposition 6}, p.~130}
}

@article{PS,
  author={Perucca, Antonella and Sgobba, Pietro},
  title={{K}ummer theory for number fields and the reductions of algebraic numbers {II}},
  journal={Uniform Distribution Theory},volume={15},number={1},pages={75--92},year={2020},
  note={\href{https://doi.org/10.2478/udt-2020-0004}{doi:10.2478/udt-2020-0004}}
}

@misc{Per,
  author={Perucca, Antonella}, title={Prescribing valuations of the order of a point in the reductions of abelian varieties and tori},
  howpublished={\href{https://arxiv.org/abs/0712.2812}{arXiv:0712.2812v4}},year={2008}
}

@misc{Mo,
  author={Moree, Pieter},title={On primes {$p$} for which {$d$} divides {$\operatorname{ord}_p(g)$}},
  howpublished={\href{https://arxiv.org/abs/math/0407421}{arXiv:math/0407421}},year={2004},
  note={Theorem 1, attributed to {W}iertelak}
}

@misc{Kelley,
  author={Kelley, Zander},title={Roots of sparse polynomials over a finite field},
  howpublished={\href{https://arxiv.org/abs/1602.00208}{arXiv:1602.00208}},year={2016},
  note={Lemma 4.1. \href{https://doi.org/10.1112/S1461157016000334}{doi:10.1112/S1461157016000334}}
}

@article{Wi,
  author={Wiertelak, K.},title={On the density of some sets of primes, {IV}},
  journal={Acta Arithmetica},volume={43},number={2},year={1984},pages={177--190},
  note={\href{https://doi.org/10.4064/aa-43-2-177-190}{doi:10.4064/aa-43-2-177-190}, Theorem 2, (3.6), p.~180}
}
\endgroup
\appendix
\section{The deficit for a prescribed content}\label{ap:def}
\begin{proof}[Proof of Proposition~\ref{pr:def}]
By \eqref{eq:euler} and Lemma~\ref{le:sector}, the deficit is, up
to \(O_S(1)\), the reciprocal weight \(W\) through \(Y=e^M\) of primes
in the required sector whose odd order part fails to divide \(m\).
Indeed the actual tail above \(Y\) is \(O_S(1)\) by
Proposition~\ref{pr:union} for \(M\) large, and by Mertens and the same
proposition for bounded \(M\). The prime 2 and the primes of \(S\) may be omitted at bounded cost.

\emph{Lower bound.} On \((x,2x]\) take \(\eta=1/640\),
\(P\le x^\eta\) and retain \(h=h_\ell\le x^\eta\).
Let \(R_0\) be the odd part of the conductor of \(\Q(\sqrt g)\).
Put \(r=3\) for the difference and \(r=\max(3,t+2)\) for the sum.
Impose
\[
 q\equiv1\bmod\lcm(R_0,h),\quad \vl_2(q-1)=r,\quad
 \vl_2(o_q)=\begin{cases}0&(-),\\t+1&(+),\end{cases}
 \quad g\notin(\F_q^\times)^\ell .
\]
These primes fail the odd condition since
\(\vl_\ell(o_q)=\vl_\ell(q-1)>\vl_\ell(m)\).
For \(D'=2^{r+1}\lcm(R_0,h)\), \(d=2^r\ell\) the specified
cyclotomic coordinate has quadratic character \(+1\).
The translation is uniform among even residues. The dyadic requirement
has probability at least \(1/4\), since the difference requires zero
modulo 8 and the sum requires valuation \(r-t-1\in\{1,2\}\).
Independently, the odd nonpower test has probability \(1-1/\ell\).
The density is therefore \(\gg_S1/(Ph)\). The degrees are
\(O_S(x^{4\eta})\). Equations~\eqref{eq:fsw} and \eqref{eq:disc}
give a lower bound for the sum of counts of
\[
 a_S x H_0(x^\eta)/(P\log x)-O_S(x^{1-1/32+5\eta}\log x)
\]
for some \(a_S>0\). Two different events require \(q\equiv1\bmod Phh'\).
The modulus is at most \(x^{3\eta}\) and its totient is \(\gg Phh'\).
Brun--Titchmarsh therefore bounds the sum of pair counts by
\(b x H_0(x^\eta)^2/(P\log x)\) with absolute \(b>0\).

For event multiplicity \(j\), independent thinning followed by the first
two inclusion--exclusion terms gives
\(\ind_{j>0}\ge\lambda j-\lambda^2\binom j2\) for \(0\le\lambda\le1\).
Choose \(\lambda=\min(1,a_S/(2b))/(1+H_0(x^\eta))\).
This replaces \(H_0\) in the lower bound by a constant times
\(\min(1,H_0)\). Divide by \(2x\) and sum complete dyads through \(Y\).
The errors are summable. With \(u=\log x\), the integrand
\(\min(1,H_0(e^{\eta u}))/u\) has bounded total variation for
\(u\ge1\), being the product of bounded monotone factors.
The sum thus differs from the integral divided by \(\log2\) by \(O(1)\).
Scaling by \(\eta\) loses at most \(\log(1/\eta)\) in the integral.
The restriction \(P\le x^\eta\) costs
\(O((1+\log(1+\log P))/P)=O(1)\) after division by \(P\).
This proves the lower estimate.

\emph{Upper bound.} Write \(T=\log M\),
\(F_0(s)=H_0(\exp(e^s))\), and let \(V\) be the first point of
\([0,T]\) where \(F_0\ge1\), or \(T\) if there is none. Above \(V\)
on this scale the sector costs \(O_S(1+(T-V)/P)\) by
Lemma~\ref{le:sector}, since \(d_t^\pm\ll1/P\), and \(T-V\le J\).
Below \(V\) a missed prime is \(q=1+kPh\) for some \(k\ge1\).
With \(s_h=\log\log h\) we have
\[
 \sum_{s_h\le V}\frac{1+V-s_h}{h}
 =F_0(V)+\int_0^V F_0(s)\dd s\le 4/3+J.
\]
Here \(h\ge3\) and the first crossing jumps by at most \(1/3\).

Group \(j\le s_h<j+1\) and put \(\epsilon=(1+V-j)^{-2}\).
For \(k\ge h^\epsilon\), partial summation of Brun--Titchmarsh from
\(Ph\,h^\epsilon\) to \(\exp(e^V)\) costs
\[
 \ll\frac{1+\log^+(e^V/(\epsilon\log h))}{\ph(Ph)}
 \ll\frac{1+V-s_h}{Ph},
\]
where \(\log^+x=\max(0,\log x)\). Indeed the endpoint is
\(O(1/(Ph))\) by counting integers and the integral has denominator
\(x\log(x/(Ph))\). An empty interval costs zero. For \(k<h^\epsilon\)
and \(h=\ell^a,\ a\ge2\), trivial counting costs \(O(1/P)\) in total
by convergence of \(\sum_{\ell,a\ge2}(1+a\log\ell)/\ell^a\).

For \(h=\ell\) prime we use, uniformly in integers \(B\ge1,\ z\ge3\),
\begin{equation}\label{eq:pair}
 \#\{\ell\in(z,2z]:\ell,\ B\ell+1\ {\rm prime}\}
 \ll \frac B{\ph(B)}\frac z{\log^2z}.
\end{equation}
For odd \(B\) this count is zero. For even \(B\), repeat
Lemma~\ref{le:avoid} excluding zero and also \(-B^{-1}\bmod p\)
when \(p\nmid B\). The CRT errors and truncation estimate are unchanged,
and \(1-2/p\le(1-1/p)^2\) gives the stated product bound.
With \(B=kP\), sum on dyads for \(\log\ell\ge e^j\) to obtain
\(O(1/(\ph(kP)e^j))\) for each \(k\). Here \(k\le\exp(\epsilon e^{j+1})\).
Since \(\ph(kP)\ge\ph(k)\ph(P)\) and
\(\sum_{k\le K}1/\ph(k)\ll1+\log K\), the shell costs
\(O((e^{-j}+\epsilon)/P)\). The latter summatory estimate follows by
expanding \(k/\ph(k)=\sum_{d\mid k}\mu^2(d)/\ph(d)\) and using the
convergent product for \(\sum\mu^2(d)/(d\ph(d))\). Summing the shells
proves the upper estimate.
\end{proof}

\section{Full prime-power tests and the historical bound}\label{ap:tests}
For \(q\nmid6\) put \(\theta=3\cdot2^{-n}\). Say that \(q\) passes at
\(\ell\) if \(\ell\nmid\ord_q(\theta)\), equivalently if \(\theta\)
is an \(\ell^{\vl_\ell(q-1)}\)-th power. Fix \(A_0>0\) and impose all
tests at \(\ell\le(\log q)^{A_0}\). Define
\[
 U_\ell=1-\frac{\ell}{\ell^2-1},\qquad
 \alpha_i=3e^{-\gamma}J_i\prod_{\ell\ge5}
 \frac{U_\ell}{1-1/\ell},\quad
 (J_0,J_1)=(13/48,43/192)
\]
where products over \(\ell\) are over primes.
\begin{prop}\label{pr:tests}
Uniformly in \(n\ge2\) held fixed within the sum, with \(i=n\bmod2\),
\[
 \sum_{\substack{3<q\le x\\q\ {\rm passes\ all\ indicated\ tests}}}1/q
 =\frac{\alpha_i}{A_0}\log\log\log x+O_{A_0}(1).
\]
\end{prop}
\begin{proof}
On \((X,2X]\) write \(u=\log\log X\) and freeze the cutoff \(z\)
at either endpoint. For each tested prime choose the least integer
\(b_\ell\) with \(\ell^{b_\ell}\ge Y=(\log X)^{A_0+5}\).
Declare a failure if \(\ell^{b_\ell}\mid q-1\).
This changes at most \(O_{A_0}(X/\log^5 X)\) outcomes, by counting
integers and summing \(X/Y+1\) over the levels.

For a tuple containing 2, 3 and selected other primes put
\(D=\prod\ell^{b_\ell}\) over the tuple. In
\(\Q(\zeta_D,\theta^{1/D})\) the relative degree is \(D/2\) for
large \(X\). Indeed the valuation at 3 is one and the quadratic
conductor is 12 for even \(n\), 24 for odd \(n\), each dividing \(D\).
By the degree argument of Section~\ref{sec:count}, the pairs of
translation and unit coordinates \((b,c)\) satisfy precisely
\((-1)^b=\chi(c)\), with \(\chi\) the quadratic character of the
corresponding field. For \(e=\vl_\ell(c-1)<b_\ell\) a pass requires
\(b\equiv0\bmod\ell^e\) by the Frobenius test. These conditions
are conjugacy invariant.

We compute the probabilities with uniform unit coordinates, allowing
all valuation lengths first. For odd \(\ell\), \(e=0\) has probability
\(1-1/(\ell-1)\), and \(e=j\ge1\) has probability \(\ell^{-j}\).
The mean of \(\ell^{-e}\) is \(U_\ell\), also valid at 2 with
zero probability at \(e=0\). The translation parity couples 2 and 3.
Writing \(\chi=\chi_{-4}\chi_{-3}\) or \(\chi_{-8}\chi_{-3}\)
in fundamental discriminant notation, conditional survival at 2 is
\(2^{-e}(1+\chi(c))\). The signed mean at 3 is
\(-1/2+\sum_{j\ge1}9^{-j}=-3/8\).
At 2 it is \(-1/4+\sum_{j\ge2}4^{-j}=-1/6\) for the first
character, and \(-1/16+\sum_{j\ge3}4^{-j}=-1/24\) for the second,
since the two classes of valuation one cancel in the latter case.
Adding the products of the signed means to \(U_2U_3=5/24\)
gives \(J_0,J_1\). The other levels are independent in this finite
group model by CRT. The model truncation costs at most
\(\sum_{\ell\le z}1/\ph(\ell^{b_\ell})\ll_{A_0}(\log X)^{-5}\)
by reduction of uniform units.

Impose passes at 2 and 3, and use adjacent Bonferroni truncations of
orders \(\lfloor u\rfloor,\lfloor u\rfloor+1\) for failures at the other
levels. In the truncated model their sum of probabilities is
\(\lambda=O_{A_0}(1+\log u)\) by Mertens. The difference between
the model bounds is at most \(\lambda^j/j!=O_{A_0}(u^{-4})\)
at the intervening order \(j\asymp u\). For each term
\(\log D=O_{A_0}(u^2)\), since \(\ell^{b_\ell}<\ell Y\), and
there are \(\exp(O_{A_0}(u^2))=X^{o(1)}\) terms. Equation~\eqref{eq:disc}
applies with support \(\{2,3\}\), uniformly in \(n\). Thus
\eqref{eq:fsw} for each corresponding class union, summed over the
terms, has total error \(X^{1-1/32+o(1)}\) on any initial portion
of the dyad. This justifies transferring the model bounds.

The density to the required accuracy is
\[
 J_i\prod_{5\le\ell\le z}U_\ell
 =\frac{\alpha_i}{\log z}+O((\log z)^{-2}),
\]
since \(U_\ell/(1-1/\ell)=1-1/((\ell-1)^2(\ell+1))\) and the
Mertens product with 2 and 3 removed has leading constant
\(3e^{-\gamma}\). Both endpoint cutoffs give
\(\alpha_i/(A_0u)+O_{A_0}(u^{-2})\). Monotonicity brackets the moving
test between them. For \(X\le T\le2X\), partial summation therefore
gives reciprocal mass
\[
 \frac{\alpha_i}{A_0}\int_X^T
 \frac{\dd t}{t\log t\log\log t}
 +O_{A_0}\left(\frac1{\log X(\log\log X)^2}\right).
\]
The error is summable over dyads, including a last partial dyad.
\end{proof}

Every actual divisor prime passes all these tests. Take \(A_0=1\)
and \(x=n\). The larger primes of \(2^n-3\) number at most
\(n\log2/\log n\), hence cost \(O(1/\log n)\) in reciprocal mass.
Exponentiation gives
\(F(n)\ll(\log\log n)^{\alpha_i}\) for all sufficiently large \(n\).
Since \(\alpha_1<\alpha_0<(13/16)e^{-\gamma}\), this recovers
the earlier order on the present external basis. The test population
has divergent reciprocal mass for each fixed \(A_0\), whereas the
actual divisors have uniformly bounded mass. A majorant based solely
on these passes cannot prove boundedness by summing their reciprocals.

\section{A uniform law for moving progressions}\label{ap:law}
\begin{prop}
Fix \(k\ge1\). Let \(H_1\to\infty\) through integers and take integral
\(A_i,D_i\) such that \(A_i+D_i m\ge2\) for every
\(0\le m<H_1,\ 1\le i\le k\). Set
\(G(z)=(\mathcal L(A_i+D_i z))_{i=1}^k\).
For \(Z\) Haar uniform on \(\Zh\),
\[
 \sup_{\operatorname{Lip}(f)\le1}
 \left|\frac1{H_1}\sum_{m=0}^{H_1-1} f(G(m))-\E f(G(Z))\right|
 \ll_k(\log H_1)^{-2}.
\]
The Lipschitz constant uses Euclidean distance. The estimate is uniform
in the maps and also holds after coordinatewise exponentiation.
\end{prop}
\begin{proof}
Write \(U=\log H_1,\ y=U/100,\ T=\exp(U^2)\), and
\(M_y=\prod_{p\le y}p^{\lfloor4\log y/\log p\rfloor}\).
Then \(\log M_y\sim4y\) by the prime number theorem, hence
\(M_y\le H_1^{1/10}\) eventually. Condition on one common
\(m=s\bmod M_y\). The residue probabilities under the two laws
differ in total absolute sum by \(O(M_y/H_1)\). The parameter
\(m'=(m-s)/M_y\) is now Haar uniform or runs through
\(N_s=H_1/M_y+O(1)\) consecutive integers. Constant coordinates agree.
For another coordinate put \(M=|D_i|M_y,\ s_i=A_i+D_i s\).
Each nonempty event in Section~\ref{sec:max} has conditional period
\(r=E(q,j)/(E(q,j),M)\), so its two probabilities are \(1/r\)
and \(1/r+O(1/N_s)\).

Truncate at prime bases through \(T\) with uniform error \(O_k(U^{-2})\).
Keep frozen terms \(r=1\) and first powers with \(r=p\) a prime in
\((y,U^3]\). The kept terms are finite, since each retained power
divides some \(2^{Mp}-1\) or \(2^M-1\). Call the resulting vector \(G_0\).
All rounding errors in event probabilities cost \(O_k(U^2/N_s)\),
by the harmonic sum and the convergent higher-power majorant.
For \(q\le y\), an unfrozen power must exceed \(y^4\), since its
order divides \(\ph(q^j)\). Their total cost is \(O(y^{-3})\).
For \(q>y^4\) higher powers cost \(O(y^{-4})\).
For \(y<q\le y^4\) the part of \(q-1\) supported through \(y\)
divides \(M_y\). Thus any unfrozen period exceeds \(y\), and the
higher powers cost \(O(y^{-1}\sum_{q>y}q^{-2})=O(y^{-2})\).

For first powers use
\(\sum_{q\le T,\ q\equiv1\bmod d}1/q\ll\log U/\ph(d)\)
for \(d\ge2\), by counting through \(2d\) and applying Brun--Titchmarsh
on successive dyads. If \(\ell\le y\) divides \(r\), then
\(q\equiv1\bmod\ell^{1+\lfloor4\log y/\log\ell\rfloor}\).
Their combined cost is \(O(y\log U/y^4)\).
For composite \(r\) supported above \(y\), take \(pp'\mid r\), allowing
equality of the primes. Using the probability bound \(1/(pp')\) and
\(q\equiv1\bmod pp'\) costs
\(O((\log U)(\sum_{p>y}p^{-2})^2)=O(y^{-2})\)
by the prime number theorem. Prime \(r>U^3\) cost
\(O(U^{-3}\log U)\) by Mertens. Thus under either conditional law
\(\E\|G-G_0\|\ll_k U^{-2}\).

Write \(G_0=C_s+\sum_{y<p\le U^3}X_p(m'\bmod p)\), with
nonnegative vectors independent under conditional Haar measure.
We claim \(\sum_p\E_{\rm Haar}\|X_p\|\ll_k1/(U\log U)\).
A possible first power has \(q=hp+1\) and costs at most \(1/(qp)\).
For \(q\le U^{1000}\) use \eqref{eq:pair} on \(P<p\le2P\)
with \(B=h\). Weighting by \(1/(hP^2)\) and summing \(h\le U^{1000}\)
costs \(O(\log U/(P\log^2P))\). Summing dyadic \(P\ge y\) suffices.

For \(q\in(Q,2Q]\), \(Q\ge U^{1000}\), every possible prime passes
the power tests of prime degree on \(3\cdot2^{-s_i}\) for \(5\le\ell\le y\)
prime, because the exponent is fixed modulo those levels.
In addition \(q\equiv1\bmod p\). In the sieve of
Proposition~\ref{pr:union}, for squarefree \(d\le y^2\) on the
test primes, adjoin \(\zeta_p\) to each splitting field. These
fields are unramified at \(p>y\), hence disjoint from the totally
ramified \(\Q(\zeta_p)\). The intersection density becomes
\(1/((p-1)d)\). The same argument holds if \(s_i\) is negative,
since the valuation at 3 stays one. Equations~\eqref{eq:disc}
and \eqref{eq:fsw} give the conservative error
\(O((pd)^3 Q^{1-1/32}\log^2(Qpd))\) per intersection.
With sieve support \(y\) the total is
\(O(U^{17}Q^{1-1/32}\log^2(QU))\).
The denominator is \(\gg\log y\) by grouping by radicals coprime to 6.
Thus the count is \(\ll Q/((p-1)\log Q\log y)\), since the error
is absorbed in the stated range. Weight by \(1/(pQ)\) and sum dyads
through \(T\) to get \(O((\log U/\log y)\sum_{p>y}p^{-2})\).
This proves the claim.

For \(\|\xi\|\le c_k U^2\) put \(a_p=\exp(i\langle\xi,X_p\rangle)-1\)
and \(K=\lfloor U/(100\log U)\rfloor\). Choose \(c_k>0\) small
enough that \(\sum\E_{\rm Haar}|a_p|\le K/10\).
Expand \(\prod(1+a_p)\) in degrees below \(K\). Stopping each branch
at its \(K\)-th chosen factor leaves products of modulus one, so
the remainder is bounded by \(\sum_{|J|=K}\prod_{p\in J}|a_p|\).
Its Haar mean is at most \((K/10)^K/K!\le(e/10)^K\).
A term of degree \(j\le K\), also with absolute values, has size at
most \(2^j\) and period at most \(U^{3j}\). Its means differ by
at most \(2^{j+1}U^{3j}/N_s\). There are at most \(U^{3j}\) terms.
Since \((2U^6)^K=H_1^{.06+o(1)}\), the summed discrepancy through
degree \(K\) is \(O(H_1^{-1/2})\). This also controls the empirical
remainder. The two characteristic functions for \(G_0\) thus differ
by \(O(e^{-cK})\) on the indicated ball for some \(c>0\).

Finally subtract \(f(0)\) and extend from a fixed bounding cube by
periodic reflection. The cube exists by boundedness and positivity
of the summands. Convolve in each rescaled coordinate with the
normalized kernel \((\sin(Jx/2)/\sin(x/2))^4\). Its integral is
\(\asymp J^3\) by considering \(|x|\le1/J\) and the majorant
\(O(\min(J,1/|x|)^4)\) on \([-\pi,\pi]\). Its normalized first
absolute moment is \(O(1/J)\) by the same majorant, and the degree
is \(2(J-1)\). Choose \(J\asymp_k U^2\) small enough in constant
factor for the frequency ball. The approximation costs \(O_k(U^{-2})\).
The \(O_k(J^k)\) bounded Fourier coefficients cost
\(O_k(J^k e^{-cK})=o(U^{-2})\) in comparison. Restore the discarded
terms, average over residues and use that exponentiation is Lipschitz
on the fixed cube. This proves both assertions.
\end{proof}

\section{A finite-field comparison}\label{ap:ff}
Let \(A,B\in\F_q[T]\) be nonzero, coprime and multiplicatively
independent in \(\F_q(T)^\times\). Put \(D=\deg A+\deg B\).
For positive \(a,b,d\), let \(Q=q^d,\ L=Q-1,\ h=(a,b,L)\).
The number of distinct \(x\in\F_Q\) with \(A(x)^a=B(x)^b\) is at most
\(D\lfloor\sqrt{Lh}\rfloor\). For \(h<L\) the short vector also
follows from Kelley \cite[Lemma 4.1]{Kelley} with \(n=L/h\).
At \(h=L\) his range \(1\le e\le n-1\) is empty. The lattice below
then contains \((L,0)\), of norm \(L=\sqrt{Lh}\).
The following direct proof covers both cases.

The vector \((a,b)\bmod L\) has order \(L/h\), so
\(\Z(a,b)+L\Z^2\) has index \(Lh\). The integer square from zero
to \(\lfloor\sqrt{Lh}\rfloor\) in each coordinate contains more
points than this index. Two in one coset give a nonzero difference
\((u,v)\) in the lattice with the required sup norm.
By coprimality both values at a solution are units. With
\(w^\pm=\max(\pm w,0)\), each solution is a root of
\(A^{u^+}B^{v^-}-A^{u^-}B^{v^+}\). Independence makes this polynomial
nonzero, and its degree gives the bound.

If \((a,b)=1\), each distinct monic irreducible factor of degree \(d\)
of \(F=A^a-B^b\) supplies \(d\) distinct roots over \(\F_{q^d}\).
There are at most \(Dq^{d/2}/d\) such factors. With \(|P|=q^{\deg P}\),
geometric majorization gives
\[
 \log\sum_{\substack{G\mid F\\G\ {\rm monic}}}|G|^{-1}
 \le\sum_{P\mid F,\ P\ {\rm monic\ irreducible}}
       -\log(1-|P|^{-1})
 \le2D\sum_{d\ge1}\frac{q^{-d/2}}d=-2D\log(1-q^{-1/2}).
\]
Multiplicity in positive characteristic does not affect the root
count used here. The analogous integer argument lacks a common
modulus \(q^d-1\) at a given scale.

\section{Verification of the progression}\label{ap:compute}
The two tab-separated tables in \texttt{data/} are the certificate.
A row \((p,h,r)\) of the first specifies \(n\equiv r\bmod h\),
with \(h\) a power of the prime \(p\). There are 126,793 distinct
prime coordinates and their product of moduli \(B\) has 2,778,567
bits. The second table consists of rows \((q,e)\) requiring \(q^e\)
to divide the value. The verifier checks primality by trial division,
strict ordering of the target bases, and all size bounds.

For \(w=q^e\) put \(d=(B,\ph(w))\). Compute the class \(a\bmod d\)
from the intersecting prime powers by ordinary CRT. The checks
\(2^d\equiv1\bmod w\) and \(2^a\equiv3\bmod w\) suffice for the
whole class. Requiring \(\ph(w)\mid B\) would be needlessly restrictive.
The program multiplies the integers
\[
 P=\prod_{(q,e)}(q^{e+1}-1),\qquad Q=\prod_{(q,e)}q^e(q-1)
\]
by a balanced product tree. Its decisive check is
\(0<10^{15}P-1602017587267396Q<Q\).
For example, the first target is \(5^{11}\), and no factorisation of
the full value of \(2^n-3\) is used.

For the first two additional ranges the sieve marks composite \(p\)
and, for each cofactor \(m\), marks \(p\equiv-m^{-1}\bmod r\)
at every odd prime \(r\le400000\) not dividing \(m\).
It works on odd \(p\) only. No candidate equals a sieving prime,
and \(24(6.4\cdot10^9)+1<400000^2\). Thus all unmarked candidates
are prime. A successful power test consumes the coordinate before the
next cofactor. For the final two ranges sieve both linear forms in
\(k\) through the square root of the larger maximum, at most
\(1{,}600{,}000\). The forms avoid 2 and 3 automatically. For each
other prime the program marks each form's one vanishing residue.
Products for modular powering are widened to 128 bits before reduction.
The sums fit unsigned 64 bits, even bounding the number of choices by
the number of candidate coordinates and using the smallest denominator
in each interval. The exact sums in Section~\ref{sec:num} and both
Taylor floors are checked without floating-point arithmetic.
\end{document}